\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=.75in,vmargin=.65in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A rule for the Schur expansion of LLT polynomials},
            pdfauthor={Graham Hawkes}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{claim}{Claim}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem*{example}{Example}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\SYT}{SYT}
\DeclareMathOperator{\arm}{arm}
\DeclareMathOperator{\leg}{leg}
\DeclareMathOperator{\sh}{sh}
\newcommand{\nuu}{\boldsymbol\nu}
\newcommand{\F}{\mathcal F}
\newcommand{\W}{\mathcal W}
\newcommand{\ct}{\widetilde c}
\newcommand{\K}{\widetilde K}
\newcommand{\HH}{\widetilde H}
\begin{document}

\title{A rule for the Schur expansion of LLT polynomials}
\author{Graham Hawkes\\
  \small\href{mailto:grhmhwks@gmail.com}{\texttt{grhmhwks@gmail.com}}}
\date{}
\maketitle

\begin{abstract}
We give a combinatorial rule for determining the Schur expansion of LLT polynomials.
\end{abstract}

\setlength{\topsep}{5pt plus 2pt minus 1pt}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{\abovedisplayskip}

\section*{AI acknowledgment}
We used the Codex harness running on GPT Astra 6.3 for assistance with
this project. Our original solution, which addressed only the
$q,t$-Kostka case, was based in large part on the methods
of~\cite{Hawkes}. However, AI played a more substantial role in generalizing the
solution to LLT polynomials. In view of the developments of the past
week in relation to this problem, we are posting this version of the paper, despite being a draft. A more refined version
will follow in the coming weeks.

\section{Introduction}

\begin{definition}
Let $\nuu=(\nu^{(0)},\ldots,\nu^{(k-1)})$ be a tuple of skew diagrams drawn in French notation. Define a cell $u$ in row $r$ (from the bottom) and
column $c$ (from the left) of $\nu^{(i)}$ to have \emph{shifted content}
$\ct(u)=k(c-r)+i$. A pair of cells $(u,v)$ is an
\emph{attacking pair} if $0<\ct(v)-\ct(u)<k$.
A filling $F$ of $\nuu$ with positive integers
is semistandard if the entries in each component increase weakly to
the right and strictly upwards. Write $\inv(F)$ for the number of
attacking pairs $(u,v)$ with $F(u)>F(v)$. Define the \emph{LLT polynomial} by
\[
 G_{\nuu}(X;q)=\sum_{F\text{ semistandard}}q^{\inv(F)}x^F,
 \qquad x^F=\prod_{u\in\nuu}x_{F(u)}.
\]
\end{definition}

Grojnowski and Haiman~\cite{GH} proved that in the expansion
\[
 G_{\nuu}(X;q)=\sum_{\lambda\vdash n}c^\lambda_{\nuu}(q)s_\lambda(X)
\]
we have $c^\lambda_{\nuu}(q)\in\mathbb Z_{\geq 0}[q]$. An open problem has been to devise a combinatorial rule to compute these coefficients.
We describe such a rule. Our rule computes each Schur coefficient in
$2^n p(n)n^{O(1)}$ bit operations, where $p(n)$ denotes the number of
partitions of $n$.

We use the inversion form of the polynomials of Lascoux, Leclerc and
Thibon~\cite{LLT} given in~\cite[Definition~3.2]{HHL}.
Blasiak~\cite{Bla} gave a combinatorial Schur expansion for triples of
skew diagrams. Gu, Guo, Qiu and Zhang~\cite{GGQZ} and Jiang, Jing and
Liu~\cite{JJL} recently gave tableau formulas for $\K_{\lambda\mu}(q,t)$.
Jiang, Jing and Liu also gave a Schur expansion for arbitrary tuples
of vertical strips.

We now give the prerequisites for our rule.

\begin{definition}
Number the cells of $\nuu$ from $1$ to $n$ in order of increasing
shifted content, reading from top to bottom in case of a tie. We
refer to these numbers as \emph{vertices}. Given a permutation
$w=w_1\cdots w_n$ of the vertices, place $i$ in cell $w_i$. Call
$w$ \emph{semistandard} if this filling is semistandard.
Define $\inv(w)$ to be the number of attacking pairs $(u,v)$ with
$v$ preceding $u$ in $w$. We call a vertex $v$ a \emph{possible last
letter} of $\nuu$ if there is no cell immediately above $v$ or
immediately to its right in its component.
In deleting such a cell we keep the original vertex numbers and
shifted contents.
\end{definition}

\begin{definition}\label{def:pair}
Let $A$ and $B$ be two finite sets of the same cardinality consisting
of words of length $m$ in integers. Throughout the pairing we read
the words from right to left. Let $N_A(u)$ denote the number of words
of $A$ beginning with $u$ in this order and similarly define $N_B(v)$.
For the \emph{unrestricted pairing} define $C(u,v)$ for prefixes
$u,v$ of these readings as follows.
Set $C(u,\varnothing)=N_A(u)$ and $C(\varnothing,v)=N_B(v)$.
For $|u|,|v|<m$, in increasing order of $|u|+|v|$, fill in the matrix
\[
\begin{array}{c|c|c}
 &j&\\ \hline
 i&C(ui,vj)&C(ui,v)\\ \hline
 &C(u,vj)&C(u,v).
\end{array}
\]
where $i,j$ range over the possible next letters and the last column
and row give the row and column sums respectively. Visit the entries in
increasing order of $|i-j|$, breaking ties by increasing $\min(i,j)$
and any remaining ties arbitrarily, each time entering the smaller of
the two sums remaining in the row and column and subtracting it from
both. Pair two words if $C(u,v)=1$ for their full readings.
For $m>0$ and $\sum_{i\le h}N_A(i)\le\sum_{j\le h}N_B(j)$ for each
$h$ we define the \emph{restricted pairing} by the same rule with
the entries $i<j$ of the first matrix ($u=v=\varnothing$) set to zero
in advance and skipped.
\end{definition}

\begin{definition}\label{def:corners}
Fix $\lambda\vdash n$. For $n=0$ let $\W_\varnothing(\nuu)$ and
$\F_\varnothing(\nuu)$ consist of the empty word and the empty filling
respectively, and send the empty word to the empty filling.
Suppose $n>0$. Call a row of $\lambda$ \emph{removable}
if removing its last box leaves a partition. For each removable row
$a$ we define a set $\W_{\lambda,a}(\nuu)$ of semistandard words.
If $n=1$ take the only word. Otherwise remove the last box in row
$a$ and let $\rho$ be the resulting partition. Let $b$ and $c$ be
respectively the largest removable row index of $\rho$ less than $a$
and the smallest one at least $a$, whenever these exist. For each
possible last letter $v$ of $\nuu$ let
\[
 L=\W_{\rho,b}(\nuu\setminus v),\qquad
 U=\W_{\rho,c}(\nuu\setminus v)
\]
whenever $b,c$ respectively exist. If only $b$ exists, append $v$ to
each word of $L$ whose last letter is greater than $v$. If only $c$
exists, append $v$ to each word of $U$ whose last letter is less than
$v$. If both exist, for each inversion number use
the restricted pairing of Definition~\ref{def:pair} on the words of
$L$ and $U$ of this inversion number. If $x\in L$ ends in $i$ and
its partner $y\in U$ ends in $j$, append $v$ to $y$ precisely when
$j<v<i$.
Take the union over all $v$ to obtain $\W_{\lambda,a}(\nuu)$.
Define $\W_\lambda(\nuu)=\W_{\lambda,\ell(\lambda)}(\nuu)$.
To each $w\in\W_\lambda(\nuu)$ associate a filling by placing $1$ in
the first $\lambda_1$ cells of $w$, $2$ in the next $\lambda_2$ cells,
and so on. Let $\F_\lambda(\nuu)$ be the set of these fillings.
\end{definition}

\begin{theorem}\label{th:main}
Let $\nuu$ be a tuple of skew diagrams with $n$ cells in all and let
$\lambda\vdash n$. All pairings in Definition~\ref{def:corners} are
well defined. The map from $\W_\lambda(\nuu)$ to $\F_\lambda(\nuu)$
is a bijection preserving inversion number. These fillings are
semistandard and
\[
             c^\lambda_{\nuu}(q)=
             \sum_{F\in\F_\lambda(\nuu)}q^{\inv(F)}.
\]
\end{theorem}

\begin{definition}\label{def:ribbon}
Let $\mu\vdash n$ and read its diagram by columns from left to
right, each from top to bottom. For a standard Young tableau
$P\in\SYT(\lambda)$, $\lambda\vdash n$, let $D(P)$
consist of the cells in positions $j$ for which the next cell is in
the same column and $j+1$ lies in a higher row of $P$ than $j$.
Let $k$ be the number of columns of $\mu$. For any subset $D$ of the
cells above the bottom row of $\mu$ define $\nuu_D$ to be the
following tuple of $k$ ribbons. Column $i+1$ gives the ribbon
$\nu^{(i)}$ which, read from its northwest end, takes a step
down after each cell in $D$ and a step to the right after each other
cell except the last. Place $\nu^{(i)}$ so that the cell coming from
row $r$ of $\mu$ has shifted content $i-kr$.
\end{definition}

\begin{definition}\label{def:kostka}
Fix $\lambda,\mu\vdash n$. For $P\in\SYT(\lambda)$ define the word
$p_1\cdots p_n$ by letting $p_i$ be the position of $i$ when reading
$P$ from left to right across rows from top to bottom.
For each $D$ as above consider the two sets
\[
 \{p_1\cdots p_n:P\in\SYT(\lambda),\ D(P)=D\}
 \qquad\text{and}\qquad \W_\lambda(\nuu_D)
\]
which we pair by the unrestricted pairing of Definition~\ref{def:pair},
taking all inversion numbers together. Define $w(P)$ to be the partner
of $p_1\cdots p_n$ for $D=D(P)$.
For a cell $u$ of $\mu$ write $\arm(u)$ and $\leg(u)$ for the
numbers of cells to its right and above it, respectively.
\end{definition}

\begin{corollary}\label{cor:kostka}
For $\lambda,\mu\vdash n$ the two sets of Definition~\ref{def:kostka}
have the same cardinality for every $D$. Thus $w(P)$ is well defined
and the coefficient of $s_\lambda$ in the modified
Macdonald polynomial $\HH_\mu(X;q,t)$ is
\[
 \K_{\lambda\mu}(q,t)=
 \sum_{P\in\SYT(\lambda)}
 q^{\inv(w(P))-\sum_{u\in D(P)}\arm(u)}
 t^{\sum_{u\in D(P)}(1+\leg(u))}.
\]
\end{corollary}

\begin{example}
Let $\lambda=(4,3)$ and $\mu=(3,2,1,1)$. Take $D$ to consist of
the third cell in column order. The vertices in $\mu$ and in
$\nuu_D$ are
\[
 \begin{array}{ccc}1\\2\\3&4\\5&6&7\end{array}
 \qquad\longmapsto\qquad
 \left(\begin{array}{ccc}1&2&3\\&&5\end{array},\
       \begin{array}{cc}4&6\end{array},\ 7\right).
\]
The shifted contents are $-12,-9,-6,-5,-3,-2,-1$ in vertex order.
The attacking pairs are $34,45,56,57,67$, writing $ij$ for $(i,j)$.
Deleting the top corner of $(4,3)$ gives $(4,2)$ with both rows
removable. The possible last letters of $\nuu_D$ are $3,6,7$.
For each $v$ and inversion number $d$, the words of $L$ and $U$
are paired in the order shown in the table.
\[
\begin{array}{ccccc}
\toprule
v&d&L&U&\text{Words retained after appending }v\\
\midrule
3&0&451267&456712&4567123\\
3&1&461257&145726&\\
3&2&571246,\ 471256&125746,\ 146725&\\
6&1&571234,\ 451237&125734,\ 145723&1457236\\
7&1&451236&145623&\\
\bottomrule
\end{array}
\]
For $v=3$ and $d=2$ both words of $L$ end in $6$. In the matrix
at $(6,\varnothing)$ we compare the penultimate letters $4,5$ of
the words of $L$ with the last letters $6,5$ of the words of $U$.
We put a $1$ first at $(5,5)$ and then at $(4,6)$. Thus $471256$
is paired with $146725$ and $571246$ with $125746$.

To see where $145723$ comes from, delete $6$ and then $3$. The words
with no inversions at the two corners of $(4,1)$ are $41257$ and
$14572$. Since $2<3<7$ we append $3$ to $14572$.

For $v=6$ the words of $U$ end in $4$ and $3$, both less than $6$.
We first pair the words ending in $4$. This leaves $451237$ paired
with $145723$, and $3<6<7$. The two retained words give, in vertex
order, the fillings $2221111$ and $1221121$. The first inverts $34$
and the second inverts $34$ and $67$, giving
$c^{(4,3)}_{\nuu_D}(q)=q+q^2$.

The two tableaux with $D(P)=D$ give the following words and partners.
\[
\begin{array}{@{}cccc@{}}4&5&7\\1&2&3&6\end{array}
\ \longmapsto\ 4561273\ \longleftrightarrow\ 4567123
\qquad
\begin{array}{@{}cccc@{}}4&5&6\\1&2&3&7\end{array}
\ \longmapsto\ 4561237\ \longleftrightarrow\ 1457236
\]
Indeed the unrestricted pairing matches $3$ with $3$ and then $7$ with $6$.
The cell in $D$ has arm $1$ and leg $2$, giving the two terms
$t^3$ and $qt^3$. Here are all the nonempty classes, writing the
positions of the cells in $D$ in column order.
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{c|ccccccccc}
D&\varnothing&1&2&15&3&25&13&35&135\\ \hline
c^{(4,3)}_{\nuu_D}(q)&q^3&q^2+q^3&q+2q^2&q^2&q+q^2&q+q^2&q^2&q&q\\
\text{factor}&1&t&t^2&t^2&q^{-1}t^3&t^3&q^{-1}t^4&q^{-1}t^4&q^{-1}t^5
\end{array}
\]
Multiplying and summing gives
\[
 \K_{(4,3),(3,2,1,1)}(q,t)=
 q^3+(q^2+q^3)t+(q+3q^2)t^2+(1+2q+q^2)t^3+(1+q)t^4+t^5.
\]
\end{example}

\section{Proof}

\begin{claim}\label{cl:pair}
Both pairings of Definition~\ref{def:pair} give well-defined bijections
from $A$ to $B$ under their respective hypotheses. In either case
$C(u,v)$ counts the matched pairs $(x,y)\in A\times B$ such that,
when read from right to left, $x$ begins with $u$ and $y$ begins
with $v$. In the restricted pairing the last letters satisfy $x_m\ge y_m$.
\end{claim}
\begin{proof}
We show by induction on $|u|+|v|$ that the matrix at $(u,v)$ has
the prescribed row and column sums. First observe that
\[
 \sum_i C(ui,v)=C(u,v)=\sum_j C(u,vj).
\]
If $v=\varnothing$ the first equality follows by grouping the words
of $A$ beginning with $u$ according to their next letter. If $v=v'j$
it holds by induction since it is precisely the condition on the sum
of column $j$ in the matrix at $(u,v')$. The second equality follows
similarly.

Except in the first matrix of the restricted pairing we visit every
entry. If some row has a positive remainder at the end, so does some
column since the two totals are equal. But at their intersection we
subtract the smaller remainder from both, leaving at least one equal
to zero.

Suppose we fail to exhaust row $i$ of the first restricted matrix.
Follow this row from column $i$ down through the columns of smaller
index. Each column $j\le i$ is exhausted by the time we finish with
$(i,j)$ and no row of index greater than $i$ has yet contributed to
it. Thus $\sum_{j\le i}N_B(j)<\sum_{j\le i}N_A(j)$, a contradiction.

Since entries tied after comparing $|i-j|$ and $\min(i,j)$ lie in
different rows and columns, the result is independent of the order
in which we fill these entries. Summing over all full readings
extending $u,v$ gives $C(u,v)$ by the row and column sums. In
particular for a full reading $u$ of a word in $A$ the sum over all
full readings of words in $B$ is $C(u,\varnothing)=1$, and similarly
for $B$. Since all entries are nonnegative integers, this gives the
desired bijection. In the restricted pairing $x_m\ge y_m$ by construction.
\end{proof}

\begin{definition}\label{def:record}
Call $i$ a \emph{descent} of a word $w$ if $w_i>w_{i+1}$ and
of a standard tableau $A$ if $i+1$ is in a higher row than $i$.
Write $\sh A$ for the shape of $A$ and $A|_m$ for its restriction
to the first $m$ entries. We say $A$ \emph{ends in row} $a$ if its
largest entry is in row $a$. For each addable row $j$ define a
\emph{child} $A+j$ of $A$ by placing the next entry in row $j$,
and call $A$ its \emph{parent}.
For a set of words of length $n$ define a \emph{recording} to be
an assignment to each word $w$ of a standard tableau $T(w)$ of size
$n$ with the same descents, satisfying the following condition.
For $1\le m\le n$ and fixed $w_{m+1}\cdots w_n$ the number of words
with $T(w)|_m=A$ depends only on $\sh A$. If we fix $w_m$ as well,
it may also depend on the row in which $A$ ends.
\end{definition}

\begin{definition}
Define a \emph{possible suffix} to be a suffix of a semistandard
word on $\nuu$. Given such a suffix $s$, delete its
vertices from right to left and let $\eta$ be the remaining tuple.
For a possible last letter $v$ of $\eta$ define
\[
 e_\eta(v)=\#\{u:(v,u)\text{ is an attacking pair in }\eta\}.
\]
Given a recording for each inversion number on $\nuu$, say that a
semistandard word $w$ on $\eta$ is \emph{recorded at} $A$ before $s$
if $T(ws)|_{|w|}=A$, using the recording for $\inv(ws)$.
\end{definition}

\begin{claim}\label{cl:corners}
Suppose that for each tuple and each inversion number we have a recording
of the semistandard words of that inversion number. Then all the
pairings in Definition~\ref{def:corners} are well defined.
Fix a possible suffix $s$ on $\nuu$ leaving $\eta$ of size $m\ge1$.
Let $A$ be a standard tableau of shape $\lambda\vdash m$ ending in
row $a$. For each $d$ and each possible last letter $v$ of $\eta$,
the number of words on $\eta$ recorded at $A$ before $s$ which have
inversion number $d$ and end in $v$ equals
\[
 \#\{w\in\W_{\lambda,a}(\eta):\inv(w)=d,\ w_m=v\}.
\]
At each $d$ the count summed over $v$ is independent of the removable row $a$,
and for every $h$ the count summed over $v\le h$ increases weakly with
$a$. Let $\phi$ be an increasing bijection from the vertices of $\eta$
to those of another tuple $\eta'$. Suppose $\phi$ maps the attacking
pairs of $\eta$ onto those of $\eta'$, and likewise for pairs of
horizontal neighbors and pairs of vertical neighbors. Then the displayed
count is unchanged if we replace $\eta$ by $\eta'$ and $v$ by $\phi(v)$.
\end{claim}
\begin{proof}
Fix a possible suffix $s$. Clearly we may precede $s$ by any
semistandard word on $\eta$ since we restore each cell with no
cell to its right or above it. Moreover appending a possible last letter
$v$ of $\eta$ to a word on $\eta\setminus v$ adds $e_\eta(v)$
inversions. Thus in fixing the inversion number before a given
suffix we are also fixing the inversion number of the entire word.

Suppose $m>1$. Fix $d$ and a possible last letter $v$ and consider just the words $w$ on
$\eta\setminus v$ with $d-e_\eta(v)$ inversions. Let $\rho\vdash m-1$
have removable rows $r_1<\cdots<r_p$ and addable rows
$a_1=1,a_2=r_1+1,\ldots,a_{p+1}=r_p+1$. For $B\in\SYT(\rho)$
let $x_j$ be the number of $wv$ recorded at $B+a_j$ before $s$.
Since $v$ is fixed this is independent of $B$. Now take $B$ ending
in row $r_i$. Since $B+a_j$ has a descent at $m-1$ precisely when
$j>i$,
\begin{equation}\label{eq:partial}
 x_1+\cdots+x_i
 =\#\{w:\ w\text{ is recorded at }B\text{ before }vs
                  \text{ and }w_{m-1}<v\}.
\end{equation}
Also $x_1+\cdots+x_{p+1}$ counts all the $w$ recorded at $B$ before $vs$.

We prove the claim by induction on $m$ for all tuples and suffixes,
the case $m=1$ being immediate. By induction applied to $vs$, we may
pair $L$ with $U$ by Claim~\ref{cl:pair} whenever both rows exist,
and the right hand side of \eqref{eq:partial} counts the words of
$\W_{\rho,r_i}(\eta\setminus v)$ of the prescribed inversion number
whose last letter is less than $v$.

Still restricting to inversion number $d-e_\eta(v)$, take the
difference of \eqref{eq:partial} for $i=j$ and $i=j-1$ to obtain
$x_j$ for $1<j\le p$. Take $b=r_{j-1}$ and $c=r_j$.
By Claim~\ref{cl:pair} each word of $L$ whose last letter is less
than $v$ is paired with a word of $U$ having the same property.
Removing these partners from the words of $U$ whose last letter is
less than $v$ leaves precisely the words to which we append $v$.
Similarly $x_1$ counts the words at $r_1$ whose last letter is less
than $v$ and $x_{p+1}$ those at $r_p$ whose last letter is greater
than $v$. This proves the equality for each $v$ and also shows
inductively that the counts are unchanged
under the indicated renumberings. Summing over $v$ and applying
Definition~\ref{def:record} gives the assertion about the totals.

It remains to show that the number of words with last letter at most $h$
increases weakly with the row index. Insert a single cell $v$ in a
new component of $\eta$ so that the possible last letters of $\eta$ preceding
$v$ are precisely those at most $h$. If the cut after $h$ splits
a string of equal shifted contents, move it to the end of the string.
Only the first cell in the string can occur last since it lies
northeast of the others and a skew diagram contains the rectangle
between two such cells. Now place
component $i$ in position $2i$ of a $2k$-tuple, thus doubling all
shifted contents and preserving all attacks. Give $v$ any odd shifted
content in the gap at the cut (possibly an exterior gap), placing it
in the component given by its residue modulo $2k$ and leaving all
unused components empty.

Apply \eqref{eq:partial} to this tuple with $\rho=\lambda$, $v$ last
and $d$ increased by the number of inversions contributed by $v$.
By the equality just proved at size $m$, applied before the suffix $v$,
the desired count at $r_i$ is $x_1+\cdots+x_i$.
\end{proof}

\begin{definition}\label{def:orders}
Fix $n>0$ and an ordered partition of $S_n$ into classes.
Define \emph{word order} to be lexicographic order reading the words
from right to left and \emph{class order} to be the given order of
the classes with word order within each class. For $0\le m\le n$
define a \emph{block} at $m$
to consist of the words of one class with a given suffix
$w_{m+1}\cdots w_n$. Let $V$ be the space of functions
$S_n\to\mathbb Q$ with $S_n$ acting by $(\pi f)(z)=f(z\circ\pi)$
and $S_m$ acting on the first $m$ positions.
\end{definition}

\begin{definition}\label{def:basis}
Suppose we are given a basis $(f_w)_{w\in S_n}$ of $V$ satisfying
\begin{enumerate}
\item $f_w(w)\ne0$ and $f_w(z)=0$ for $z>w$ in word order.
\item If $w_i<w_{i+1}$, interchanging positions $i,i+1$ fixes $f_w$.
\item The span of the $f_w$ through the end of each class is stable
under $S_n$.
\end{enumerate}
For $f=\sum_w b_w f_w\ne0$ define the \emph{leading word} of $f$ to
be the last $w$ in class order with $b_w\ne0$. Define an initial span
to be the span of an initial segment of this basis in class order.
\end{definition}

\begin{claim}\label{cl:blocks}
The spans before and through any block at $m$ are stable under $S_m$.
For $1\le i\le b\le n$ the space $H_{i,b}$ of functions fixed by all
permutations of positions $i,\ldots,b$ has basis
\[
                 \{f_w:w_i<\cdots<w_b\}.
\]
\end{claim}
\begin{proof}
Let $E^-$ and $E$ be the spans before and through the class of the
block. Write $s$ for its suffix. The span through the block is
\[
 E^-+\{f\in E:f(z)=0\text{ if }z_{m+1}\cdots z_n>s
                                  \text{ in word order}\}.
\]
Indeed the greatest index in word order with a nonzero coefficient
is also the greatest argument where the function is nonzero, by
condition 1. Thus the vanishing condition keeps exactly the indices
meeting the suffix bound. Adding $E^-$ restores all earlier classes.
Both summands are stable under $S_m$ by condition 3 and the fact
that $S_m$ fixes the suffix. The strict bound gives the span before
the block.

By condition 2 the indicated functions belong to $H_{i,b}$.
Sorting positions $i,\ldots,b$ gives one such function per orbit,
and the number of orbits is $\dim H_{i,b}$.
\end{proof}

\begin{definition}\label{def:label}
We order the standard tableaux $A$ of size $m$, $1\le m\le n$,
lexicographically by the row numbers of $1,\ldots,m$.
Let $R_A$ denote the group of permutations of the entries
within the rows of $A$ and $K_A$ the signed sum of the permutations
of the entries within its columns. Writing $X^{R_A}$ for the elements
of $X\subseteq V$ fixed by $R_A$, define
\[
             V_A=\sum_{B\le A}V^{R_B},\qquad
             V_{<A}=\sum_{B<A}V^{R_B}.
\]
Throughout let $X$ be spanned by a subset of the basis. For $f_w\in X$ define
the \emph{label} $\tau_m(X,w)$ of $w$ to be the first tableau $A$
of size $m$ for which some element of $X\cap V_A$ has leading word
$w$. We call such an element a \emph{witness} for $\tau_m(X,w)=A$.
(The last tableau is a column and hence its space is $V$.) We write
$T(w)=\tau_n(V,w)$.
\end{definition}

\begin{claim}\label{cl:labels}
Let $A$ be a standard tableau of size $m$. For $m<n$, if
$j_1<\cdots<j_t$ are the addable rows of $\sh A$, then
\[
        V_{<(A+j_1)}=V_{<A},\qquad V_{A+j_t}=V_A.
\]
The labels $\tau_m(X,w)$ are the successive restrictions of
$\tau_n(X,w)$ and for an initial span $X$ agree with those in $V$.
The number of words with label $A$ at size $m$ in $X$ is
\begin{equation}\label{eq:increment}
                \dim(X\cap V_A)-\dim(X\cap V_{<A}).
\end{equation}
\end{claim}
\begin{proof}
The children $A+j_1,\ldots,A+j_t$ occur consecutively. Each requires
all row symmetries of $A$, and the last adds a singleton row, requiring
exactly those symmetries. This gives the first two identities.
Thus a leading word first appearing at $A$ appears at one of its
children at the next size. If $X$ is an initial span containing
$f_w$, every witness in $V$ with leading word $w$ already belongs to $X$.
The possible leading words of a subspace are its pivot columns upon
eliminating from the last coordinate in class order. Their
number is the dimension, and passing to a larger subspace keeps every
possible leading word. Taking the difference gives \eqref{eq:increment}.
\end{proof}

\begin{claim}\label{cl:uniform}
We have $V_A\cap\ker K_A=V_{<A}$. If $X$ is stable under $S_m$,
\eqref{eq:increment} depends only on $\sh A$. If $X$ is stable under
$S_{m-1}$, it depends only on $\sh A$ and the row in which $A$ ends.
For $X=V$ and $m=n$ it is the number of standard tableaux of shape
$\sh A$.
\end{claim}
\begin{proof}
Suppose $B<A$ and let $i$ be the first entry occurring in different
rows of $A$ and $B$. In $A$ go down the column of $i$ to the row
occupied by $i$ in $B$ and let $j$ be the entry there. Since $j<i$,
$j$ is in the same row in both tableaux. Thus $(i,j)$ interchanges two
entries in a column of $A$ and a row of $B$. Multiplying on the
right by $(i,j)$ pairs off the terms of $K_A$ with opposite signs
on $V^{R_B}$, so $K_A V_{<A}=0$.

Fix a suffix after position $m$ and number the remaining vertices
in increasing order, giving one copy of the space of functions on
$S_m$ for each suffix. In one such copy for each $B\in\SYT(\sh A)$
let $g_B$ be the indicator of the words sending the entries of each
row of $A$ onto those of the corresponding row of $B$. Clearly
$g_B\in V^{R_A}$. Evaluate $K_Ag_B$ at the word sending $A$ box
by box to $D\in\SYT(\sh A)$. For $D=B$ we get $1$ (only the
identity contributes) and for $D>B$ we get $0$ since, as above,
two entries in a row of $B$ are in the same column of $D$ and hence
cannot be brought into one row by permuting within its columns.

Thus the $K_Ag_B$ are linearly independent, giving an increase in
dimension at $A$ of at least $|\SYT(\sh A)|$ in each copy. Since
these bounds sum to $\sum_{\rho\vdash m}|\SYT(\rho)|^2=m!$ by
Robinson--Schensted~\cite[Ch.~7]{EC2}, equality holds throughout
and $V_A\cap\ker K_A=V_{<A}$. For $m=n$ there is just one copy,
giving the last assertion.

By the first assertion \eqref{eq:increment} is just
$\dim K_A(X\cap V_A)$. Suppose first that $X$ is stable under $S_m$.
Let $P_X$ fix each $f_w$ in $X$ and send the others to zero. Set
\[
 Q_X=\frac1{m!}\sum_{\pi\in S_m}\pi P_X\pi^{-1}.
\]
Since this projection onto $X$ commutes with $S_m$ it takes
$V^{R_B}$ onto $X^{R_B}$, giving
\begin{equation}\label{eq:average}
              X\cap V_A=\sum_{B\le A}X^{R_B}.
\end{equation}
Applying $K_A$ leaves just $K_A X^{R_A}$, whose dimension depends
only on shape by relabelling box by box.

Now suppose $X$ is stable under $S_{m-1}$ and write $A=P+r$ (the
case $m=1$ being immediate). For $Y\in X\cap V_{P+r}\subseteq X\cap V_P$
write $Y=Z+Z'$ with $Z\in X^{R_P}$ and $Z'\in V_{<P}$ by
\eqref{eq:average} at size $m-1$. Since $V_{<P}$ precedes every
child of $P$ we have
\[
 K_{P+r}Z=K_{P+r}Y,\qquad K_{P+j}Z=0\quad(j>r).
\]
Let $\pi$ take $P$ box by box to $Q$ of the same shape and fix $m$.
Then $\pi Z\in X^{R_Q}\subseteq X\cap V_Q$ and
$K_{Q+j}\pi Z=\pi K_{P+j}Z$. Starting at the last child of $Q$,
each equality $K_{Q+j}\pi Z=0$ for $j>r$ puts $\pi Z$ in the
preceding space by the first assertion. Thus $\pi Z\in X\cap V_{Q+r}$
and $K_{Q+r}\pi Z=\pi K_{P+r}Y$. Relabelling back gives equality
of the two image dimensions.
\end{proof}

\begin{claim}\label{cl:descent}
On each class $T$ gives a recording. Moreover, for
$1\le i\le b\le n$ and $w_i<\cdots<w_b$ we have
\begin{equation}\label{eq:run}
                  \tau_i(H_{i,b},w)=T(w)|_i.
\end{equation}
\end{claim}
\begin{proof}
Write $A_j=T(w)|_j$. We prove by induction on $i$ that $i-1$ is
a descent of $A_i$ if and only if $w_{i-1}>w_i$ (for $i>1$) and
that \eqref{eq:run} holds for all $b\ge i$. For $i=1$ there is
only one label.

Suppose $w_{i-1}<w_i$ and take a witness $Y$ for $A_{i-1}$ fixed
by $t=(i-1,i)$, using \eqref{eq:run} with $i-1$ in place of $i$
and $b=i$. Let $D$ be the first tableau of size $i$ with $Y\in V_D$.
By Claims~\ref{cl:labels} and~\ref{cl:uniform}, $D$ is a child of
$A_{i-1}$ and $K_DY\ne0$. If $i-1$ and $i$ shared a column we
would have $K_DY=K_DtY=-K_DY$. If $i$ were higher in a different
column, interchanging the two would give a standard tableau $tD>D$
and hence
\[
                    0=K_{tD}Y=tK_DY,
\]
also impossible. Thus $i-1$ is not a descent of $D$ and hence
not of $A_i$ since $A_i$ is no later among the same children.
Conversely, exactly half the permutations have $w_{i-1}<w_i$ and
for exactly half, $i-1$ is not a descent of $T(w)$. Indeed transposing
a tableau complements its descent set and by Claim~\ref{cl:uniform}
at $m=n$ each tableau occurs as often as its transpose.

Fix $b\ge i$ and let $H=H_{i,b}$. For each $w$ with
$w_i<\cdots<w_b$ let $B_i=\tau_i(H,w)$. Clearly $A_i\le B_i$. To see
that $A_i$ and $B_i$ have the same parent apply $Q_H$ of the
preceding proof (with $m=i-1$) to a witness for $A_{i-1}$.
Since $S_{i-1}$ permutes only positions preceding $i$, $H$ is
stable under $S_{i-1}$ and hence $Q_H$ preserves $V_{A_{i-1}}$.
It fixes each $f_z$ in the block of $w$ at $i-1$ (since
$z_i\cdots z_b=w_i\cdots w_b$)
and preserves the span preceding this block by Claim~\ref{cl:blocks},
so the leading word is still $w$. Thus we have a witness for
$A_{i-1}$ in $H$.

If $w_{i-1}>w_i$, $i$ is higher than $i-1$ in $A_i$ and hence in
$B_i$. If $w_{i-1}<w_i$, take for $Y$ in the first part of the
proof a witness in $H_{i-1,b}$, which we may do by induction.
Since $H_{i-1,b}\subseteq H$ we have $B_i\le D$, so $i-1$ is not
a descent of $B_i$.

Fix $\rho\vdash i-1$. For each $P\in\SYT(\rho)$ count the
occurrences of $P+j$ among the $A_i$ and among the $B_i$.
Both counts are independent of $P$. For the first, since we are
taking whole blocks at $i-1$, apply Claim~\ref{cl:uniform} to the
spans through and before each such block and subtract. For the
second apply it to $H$. Take $P$ ending in row $r$. Since the parents and descents
at $i-1$ agree we get the same count on summing over $j\le r$,
as well as over all $j$. Varying $r$ and taking differences as in
\eqref{eq:partial} gives equality for each $j$. Thus the lists
agree up to order and since $A_i\le B_i$ for each $w$ we have
\eqref{eq:run}.

Finally, fixing the suffix after $m$ (resp.\ $m-1$) in a class
gives a block at $m$ (resp.\ $m-1$). Applying
Claims~\ref{cl:labels} and~\ref{cl:uniform} to the spans through
and before the block, which are stable under $S_m$ (resp.\ $S_{m-1}$)
by Claim~\ref{cl:blocks}, and subtracting gives the required
dependence on shape (resp.\ shape and the row in which the tableau ends).
\end{proof}

\begin{definition}\label{def:graphs}
For a graph $G$ on the vertices of $\nuu$ define $I_G(w)$ to be
the set of edges $uv$, $u<v$, with $v$ preceding $u$ in $w$ and
let $d_G(w)=|I_G(w)|$. Call these edges \emph{inverted}.
For a cell $u$ in row $r$ let $\gamma(u)=(\ct(u),-r)$ and define
$J$ to be the graph with edges $uv$, $u<v$, for which
$\gamma(v)-\gamma(u)\le(k,0)$ in lexicographic order.
Let $E_{\mathrm h}$ and $E_{\mathrm v}$ be the sets of horizontal and vertical neighboring
pairs respectively. Define a \emph{row error} to be an inverted edge
of $E_{\mathrm h}$ and a \emph{column error} to be a noninverted edge
of $E_{\mathrm v}$. For each value
of $d_J$ we have two classes of words, those having an error and the
semistandard words, in that order. We use these classes in increasing
order of $d_J$, omitting empty classes.
\end{definition}

\begin{claim}\label{cl:graphs}
In each of $J\setminus E_{\mathrm h}$, $J$ and $J\cup E_{\mathrm v}$, every edge $uv$
spans a clique on $u,u+1,\ldots,v$. For a semistandard word $w$,
\[
 d_J(w)=\inv(w)+\#\{(u,v):u<v,\ \ct(u)=\ct(v)\}.
\]
\end{claim}
\begin{proof}
The differences $\gamma(v)-\gamma(u)$ for the edges in $E_{\mathrm h}$ and
$E_{\mathrm v}$ are precisely $(k,0)$ and $(k,1)$ respectively. Thus the three
bounds on this difference are $<(k,0)$, $\le(k,0)$ and $\le(k,1)$
respectively, giving the clique assertion. The edges of $J$ in
addition to the attacking pairs join cells of equal shifted content
or cells differing in shifted content by $k$ with the second cell
weakly higher. In the former case the first cell is northeast of
the second and in the latter the second is weakly northeast of the
first. Since the intervening rectangle lies in the diagram, precisely
the pairs of equal shifted content among these edges are inverted.
\end{proof}

\begin{definition}\label{def:tables}
Let $G$ be a graph on $1,\ldots,n$ in which each edge $ij$, $i<j$,
spans a clique on $i,\ldots,j$. Write $z^{ij}$ for the word obtained
by interchanging the letters $i,j$ in $z$. Define a \emph{table}
for $G$ to be an assignment of a polynomial
$P(z)\in\mathbb Q[y_1,\ldots,y_n]$ to each $z\in S_n$ such that for
each edge $ij$ of $G$
\begin{equation}\label{eq:edge}
                    P(z)\equiv P(z^{ij})\pmod{y_j-y_i}.
\end{equation}
Let $\mathcal L_d(G)$ denote the space of functions obtained from
tables whose entries have total degree at most $d$ by setting
$y_i=i$ for all $i$, with $\mathcal L_d(G)=0$ for $d<0$.
\end{definition}

\begin{claim}\label{cl:tables}
In word order the possible greatest arguments at which a function
in $\mathcal L_d(G)$ is nonzero are exactly the $w$ with $d_G(w)\le d$.
For each such $w$ the function can be chosen invariant under all
rearrangements of positions within the increasing runs of $w$.
\end{claim}
\begin{proof}
Write $\delta_{ij}=y_j-y_i$ and $\Delta_B=\prod_{e\in B}\delta_e$.
Fix $w$. We construct a homogeneous table of degree $d_G(w)$ with
$P(w)=\Delta_{I_G(w)}$ and $P(z)=0$ for $z>w$ in word order.

Divide $w$ into its maximal increasing runs and use these same
intervals of positions for every word. Define the representative
of a word to be the word obtained by sorting the letters in each
interval increasingly. Give each word the entry of its representative
(which is the greatest word it represents). For a representative $z$
write $z[e]$ for the result of interchanging the ends of the edge
$e$ in $z$ and sorting again. Clearly $z[e]>z$ if and only if
$e\in I_G(z)$ since in this case the later interval receives the
larger letter.

Fill in the representatives in decreasing order. The entries given
above through $w$ already satisfy \eqref{eq:edge} among themselves.
On reaching $z$ start with $R=0$ and take the edges of $I_G(z)$
one at a time. Let $B$ consist of the edges already treated at $z$.
For the next edge $e$ we wish to make $R$ agree with $P(z[e])$
modulo $\delta_e$. Use a bar
to indicate that the variables at the ends of $e$ have been
identified. Add $\Delta_B Q$ to $R$ where $Q$ is chosen so that
\begin{equation}\label{eq:divide}
        \overline{\Delta_B}\,\overline Q=\overline{P(z[e])-R}.
\end{equation}
This gives the desired agreement at $e$ and preserves those at the
edges of $B$. After the last edge let $P(z)=R$.

To see that we can do this take $f\in B$ and identify the variables
at the ends of $f$ as well. Since we have already treated $f$ we
have $R=P(z[f])$. If $e,f$ are disjoint, interchanging the ends
of $e$ and of $f$ in either order gives the same representative.
If they meet, list the three letters in increasing order and, starting with
$z[e]$ (resp.\ $z[f]$), write under each letter the number of the
interval containing it. Keeping the list of letters fixed, sort
the numbers under them increasingly by interchanging adjacent
inverted numbers. Each time interchange the corresponding letters
in the representative and sort within the affected intervals.
Both adjacent pairs in the list are edges by the clique property.
Again we arrive at the same representative in both cases.
Each interchange increases the representative, so all entries
used have already been filled in. Hence $P(z[e])=P(z[f])$ under
the two identifications by \eqref{eq:edge}, giving divisibility
by each $\overline{\delta_f}$.

Two such factors agree up to sign only when the corresponding edges
form a triangle with $e$. All three edges are then inverted at $z$,
so the three interval numbers have relative order $321$. Keeping
all other letters in their intervals, let $P_{123},P_{132},\ldots$
denote the entries for the other five orders, all of which have
already been filled in. On identifying the variables at the ends
of $e$ in
\[
            P_{123}+P_{231}+P_{312}-P_{132}-P_{213}
\]
we get $P(z[e])$ since the other four terms cancel in pairs by
interchanging the ends of $e$. The same holds for each of the
other two sides. Thus the difference between the displayed sum
and $R$ is divisible by the product of the differences for these
two sides before identifying the variables at the ends of $e$,
giving the required square afterwards. Since no factor occurs more
than twice this proves divisibility by $\overline{\Delta_B}$.
Take $Q=0$ if the right hand side of \eqref{eq:divide} is zero
and otherwise take the quotient, homogeneous of degree $d_G(w)-|B|$,
using just one of the two identified variables.

Conversely take the greatest word $z$ with nonzero entry in any
nonzero table of degree at most $d$. Interchanging the ends of any
edge in $I_G(z)$ gives a greater word, so by \eqref{eq:edge}
$\Delta_{I_G(z)}$ divides $P(z)$. Subtract the table constructed for
$z$ multiplied by the quotient and continue. This does not increase
the degree, so on setting $y_i=i$ the tables for $d_G(w)\le d$
span $\mathcal L_d(G)$. Since their diagonal entries remain nonzero
they give a triangular basis as desired.
\end{proof}

\begin{claim}\label{cl:square}
For each word having both kinds of errors there exist a row error $h$
and a column error $v$ such that the vertex interval of $h$ is not
contained in that of $v$.
\end{claim}
\begin{proof}
Choose one error of each kind. Suppose the interval of the row
error is contained in that of the column error. Measured using
$\gamma$, the gaps at the two ends sum to $(k,1)-(k,0)=(0,1)$,
the least positive element of $\mathbb Z^2$ in lexicographic order.
Thus the two errors share an endpoint and the other endpoints are
consecutive cells on a diagonal. Hence the diagram contains the square
\[
                  \begin{array}{cc} C&D\\ A&B\end{array}
          \qquad C<D<A<B\quad\text{in vertex order}.
\]
Follow the paths $D,C,A$ and $D,B,A$, counting a step to the left
(resp.\ down) as an error if it goes forward in the word. Since the
only containments are $[C,D]\subset[C,A]$ and $[A,B]\subset[D,B]$,
both steps on one path are errors. Take an error on the other
path (there is at least one since $D$ precedes $A$) together with
the error of opposite kind on the first path.
\end{proof}

\begin{claim}\label{cl:stable}
For the classes given by $J$ there is a basis $(f_w)_{w\in S_n}$ satisfying
conditions 1--3 of Definition~\ref{def:basis}.
\end{claim}
\begin{proof}
For each word $w$ choose a row error $h$ and a column error $v$
whenever present, using Claim~\ref{cl:square} when both are present.
Let
\[
                  G_w=(J\cup\{v\})\setminus\{h\},
\]
omitting either operation when the corresponding error is absent.
Any two distinct vertices in the interval of $v$ other than the pair $v$
itself have difference in $\gamma$ less than $(k,1)$ and hence at
most $(k,0)$, so are joined in $J$. Also $h$ is maximal under
containment in $J$ and by our choice remains so on adding $v$.
Thus every edge of $G_w$ spans a clique. Choose
$f_w\in\mathcal L_{d_{G_w}(w)}(G_w)$ as in Claim~\ref{cl:tables}
with greatest nonzero argument $w$ in word order. This gives
conditions 1 and 2 and hence a basis by triangularity.

To add an edge $ij$ multiply each entry of a table by
$(y_j-y_i)/(j-i)$, increasing the degree by one and leaving the
function unchanged on setting $y_i=i$ for all $i$. To remove an
edge do nothing. Since $h$ is inverted and $v$ is not,
$d_{G_w}(w)$ is $d_J(w)$ less one if $w$ has a row error and
$d_J(w)$ otherwise. Thus restoring $h$ and removing $v$ when
present gives a table for $J$ of degree $d_J(w)$. In passing from $G_w$ to
$J\setminus E_{\mathrm h}$ we need never restore $h$. In passing
to $J\cup E_{\mathrm v}$ we need add only $l-1$ vertical edges in
case of a column error, where $l=|E_{\mathrm v}|$, since $v$ is
already present.

Thus for any integer $b$ each $f_w$ indicated on the left belongs
to the space on the right.
\[
\begin{array}{l|l}
\text{condition on }w&\text{space}\\ \hline
 d_J(w)\le b &\mathcal L_b(J)\\
 d_J(w)<b\text{ or }d_J(w)=b\text{ with a row error}
    &\mathcal L_b(J)\cap\mathcal L_{b-1}(J\setminus E_{\mathrm h})\\
 d_J(w)<b\text{ or }d_J(w)=b\text{ with a column error}
    &\mathcal L_b(J)\cap\mathcal L_{b+l-1}(J\cup E_{\mathrm v})
\end{array}
\]
Conversely take a nonzero function in any of these spaces and let
$w$ be the last word in word order at which it is nonzero. By
Claim~\ref{cl:tables}, $d_J(w)\le b$ and at equality we must have
a row error in the second line (otherwise
$d_{J\setminus E_{\mathrm h}}(w)=b$) and a column error in the
third (otherwise $d_{J\cup E_{\mathrm v}}(w)=b+l$). Subtracting a
multiple of $f_w$ to cancel the value at $w$ and continuing we see
that in each line the indicated $f_w$ span the space on the right.

Permuting positions commutes with exchanging letters in
\eqref{eq:edge}, so each of these spaces is stable under $S_n$.
In class order the span through the last class at $b$ is the
first space and the span through the words having an error at $b$
is the sum of the last two (we used the same $f_w$ in both for a
word having both kinds of errors). This gives condition 3.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
We may assume $n>0$. By Claims~\ref{cl:graphs}, \ref{cl:stable}
and~\ref{cl:descent} we have a recording of the semistandard words
of each inversion number. Thus by Claim~\ref{cl:corners} the pairings
are well defined and, taking the empty suffix and a tableau ending in
the top row, we see that for any $A\in\SYT(\lambda)$,
\[
 \sum_{w:T(w)=A}q^{\inv(w)}
       =\sum_{w\in\W_\lambda(\nuu)}q^{\inv(w)},
\]
where on the left we take only semistandard words.

Given a semistandard filling, read its vertices in increasing order of
their entries and in increasing vertex order among equal entries to
obtain a semistandard word $w$. Place the entries so read in $T(w)$
in the order specified by its labels. This gives a semistandard
tableau from which, given $w$, we can recover the filling.

Indeed the sequences we may place along $w$ (resp.\ in $T(w)$) to
get a semistandard filling (resp.\ tableau) reading back to $w$
(resp.\ standardizing to $T(w)$) are precisely the weakly increasing
sequences strict at the descents of $w$ (resp.\ $T(w)$). For the
filling note that the lower of two cells in the same column of a
component has the larger vertex number, and for the tableau number
equal entries from left to right, noting that of two consecutive
labels the second is either higher or farther right. Since the
descent sets agree and equal entries invert no attacking pair, summing
over the standard tableaux of each shape gives
\[
 G_{\nuu}(X;q)=\sum_{\lambda\vdash n}
       \left(\sum_{w\in\W_\lambda(\nuu)}q^{\inv(w)}\right)s_\lambda(X).
\]

Finally in forming a word of $\W_\lambda(\nuu)$ we always use the
top row of the smaller partition, introducing a descent precisely
when the row just shortened disappears. Thus the successive increasing
runs have lengths $\lambda_1,\lambda_2,\ldots$. The preceding
reading argument applied to the map of Definition~\ref{def:corners}
now gives semistandardness, preservation of inversion number and
recovery of the word.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:kostka}]
Read the entries of a semistandard filling of $\nuu_D$ along
the ribbons in column order. We obtain all sequences of positive
integers whose strict decreases within columns occur precisely at
$D$, since a right step gives a weak increase and a down step a
strict decrease. Under Robinson--Schensted row insertion, starting
in the bottom row and bumping upwards, the descents of the recording
tableau are precisely the strict decreases of the sequence~\cite[Ch.~7]{EC2}.
Summing over insertion tableaux and applying Theorem~\ref{th:main} gives
\[
 \#\{P\in\SYT(\lambda):D(P)=D\}
   =[s_\lambda]G_{\nuu_D}(X;1)=|\W_\lambda(\nuu_D)|.
\]
Thus by Claim~\ref{cl:pair} each word is paired once. By the ribbon
expansion of Haglund, Haiman and Loehr~\cite[Theorem~2.2 and
Proposition~3.4]{HHL}, the contribution of $D$ is
$c^\lambda_{\nuu_D}(q)$ multiplied by
$\prod_{u\in D}q^{-\arm(u)}t^{1+\leg(u)}$, as desired.
\end{proof}

\section{Computation}\label{sec:computation}

\begin{definition}
For the two computations below take $n>0$. For an LLT polynomial
we use the vertex order, the attacking pairs and the horizontal and
vertical neighboring pairs as the input for $\nuu$.
\end{definition}

\begin{claim}\label{cl:cost}
For $\lambda\vdash n$ we can compute $c^\lambda_{\nuu}(q)$ in
$2^n p(n)n^{O(1)}$ bit operations.
\end{claim}
\begin{proof}
Let $S$ be a tuple with at least one cell left after successive deletions. For
$\rho\vdash |S|$, a removable row $a$ of $\rho$ and a possible last letter
$v$ of $S$ define
\[
 N(S,\rho,a,v,d)=\#\{w\in\W_{\rho,a}(S):
                            w_{|S|}=v,\ \inv(w)=d\}.
\]
For $|S|=1$ use the single word of Definition~\ref{def:corners}.
Otherwise remove $v$ and the box in row $a$. For $X=L$ or $U$ as
in Definition~\ref{def:corners} and fixed shorter inversion number
$d$, let $N_X(<v)$ count the words of $X$ of inversion number $d$
whose last letter is less than $v$. Define $N_X(>v)$ similarly.
By the differences in the proof of Claim~\ref{cl:corners},
\begin{equation}\label{eq:counts}
 N(S,\rho,a,v,d+e_S(v))=
 \begin{cases}
 N_U(<v)&\text{if only row }c\text{ exists},\\
 N_L(>v)&\text{if only row }b\text{ exists},\\
 N_U(<v)-N_L(<v)&\text{if both rows exist}.
 \end{cases}
\end{equation}
Sum over $v$ in the top row case for $\lambda$ on the full tuple.
By Theorem~\ref{th:main} this gives the coefficients of all powers
of $q$.

Compute each count once. There are at most $2^n$ sets $S$, at most
$p(|S|)\le p(n)$ shapes for each set, and at most $n$ choices each
of row and last letter. The inversion number is between zero and $\binom n2$.
Each entry takes polynomially many operations on integers of
$O(n\log(n+1))$ bits, since there are at most $n!$ words.
\end{proof}

\begin{claim}\label{cl:query}
Given $\mu\vdash n$ and $P\in\SYT(\lambda)$, we can compute $w(P)$
and its monomial in Corollary~\ref{cor:kostka} in
$3^{n/2}p(n)n^{O(1)}$ bit operations.
\end{claim}
\begin{proof}
Fix $D=D(P)$ and read both words of a pair from right to left.
To find $w(P)$ make $n$ passes through $p_n\cdots p_1$, obtaining
one letter of $w(P)$ on each pass. Start with $v=\varnothing$.
Just before reading $p_r$ fill in the matrix of
Definition~\ref{def:pair} at $u,v$ where $u=p_n\cdots p_{r+1}$.
For the row sums take the column indexed by the last letter of $v$
in the matrix at the same $u$ on the preceding pass. For the column
sums take the row indexed by the last letter of $u$ in the preceding
matrix on the same pass. (For $v$ or $u$ empty use the corresponding
counts $N_A(ui)$ or $N_B(vj)$ of Definition~\ref{def:pair}.)
On reaching $p_1$ append to $v$ the index of the column containing
the $1$ in row $p_1$ and start over at $p_n$ unless $|v|=n$.
Indeed if $v$ is a prefix of the partner in this reading, row $p_1$
has sum one and the $1$ gives the next letter.

For the first set $A$ of Definition~\ref{def:kostka} the input count
$N_A(u)$ is the number of tableaux $P'\in\SYT(\lambda)$ with
$D(P')=D$ whose words read from right to left begin with $u$.
Keeping the original box numbers of Definition~\ref{def:kostka},
remove corners of $\lambda$ as prescribed by $u$ and thereafter
try each corner in turn. Let $p'_j$ be the number of the box
removed when $j$ boxes remain. Whenever positions $j,j+1$ are in
the same column of $\mu$ require $p'_j>p'_{j+1}$ if the cell at
$j$ is in $D$ and $p'_j<p'_{j+1}$ otherwise. This is exactly the
descent test since we numbered boxes from the top. Take zero for a
forbidden deletion and one for the empty shape. In summing over the
choices we need only keep the remaining shape and the number of the
last box removed, if any,
giving at most $(n+1)\sum_{j=0}^n p(j)$ possibilities.

For the output counts fix the current tuple $S$, shape and removable
row. For a given proper prefix in the reversed reading count the words
having each next letter $z$, keeping the counts separate by inversion
number until the unrestricted pairing of Definition~\ref{def:kostka}.
For the empty prefix use the counts of Claim~\ref{cl:cost}. Otherwise
write the prefix as $xh$. Remove $x$ from $S$ and the indicated
corner from the shape and take $b,c$ as in Definition~\ref{def:corners}.
If only $b$ exists take the counts for $hz$ in $L$ provided the
first letter of $hz$ is greater than $x$, and zero otherwise. If
only $c$ exists take the counts in $U$ provided this letter is less
than $x$, and zero otherwise.

If both rows exist, for each shorter inversion number form the matrix
\[
 M_h(i,z)=\#\{\text{matched pairs }(w,w')\in L\times U:
             w\text{ ends in }i,\ w'\text{ has reversed prefix }hz\}.
\]
This is the matrix of Definition~\ref{def:pair} at $\varnothing,h$.
For $h=\varnothing$ the sum of row $i$ is the number of words of
$L$ ending in $i$. For $h=h'j$ take column $j$ of $M_{h'}$ for
the row sums (a missing column gives all zeros). In either case the
column sums are the counts for $hz$ in $U$ on the smaller tuple.
Only $M_\varnothing$ is restricted. If the first letter of $hz$
is less than $x$ sum the entries of column $z$ of
$M_h$ with $i>x$ and otherwise take zero. In all cases add $e_S(x)$
to the shorter inversion number to give the inversion number on $S$.

Compute the counts for all next letters together. We need them only
at intervals of $w(P)$ read from right to left since passing from
$xh$ to $h$ on the smaller tuple removes the first letter and
passing from $M_{h'j}$ to $M_{h'}$ removes the last. The start of
the interval determines the cells already removed. Thus computing the counts once per interval,
shape, row and inversion number takes at most $p(n)n^{O(1)}$
additional bit operations.

It remains to count the sets $S$ needed in \eqref{eq:counts}.
For each column of $\mu$ of height $h\ge2$ follow its ribbon from
the northwest end. At a right step the first cell precedes the
second in a semistandard word and at a down step the second precedes
the first. Thus if the later cell is in $S$ so is the earlier one.
Keep two counts of possible subsets according as the last cell
visited is in $S$ or out of $S$. Starting with $(1,1)$
replace the second count at a right step and the first at a down
step by the sum of the two, leaving the other unchanged. Thus the
smaller and larger counts are bounded by $F_h$ and $F_{h+1}$
respectively, where $F_1=F_2=1$ are the first two Fibonacci numbers,
and their sum by $F_{h+2}\le3^{h/2}$ (by induction starting with
$h=2,3$).

The $e=\mu_1-\mu_2$ columns of height one (taking $\mu_2=0$ if
needed) give the last $e$ vertices, with consecutive shifted
contents. Since they occur at the right end of the bottom row and
the row above ends to their left, they attack one another and have
identical neighbors outside the group. Thus in \eqref{eq:counts}
we need only keep the number of these vertices in $S$. Indeed the
increasing bijection between any two choices of the same size
preserves all comparisons and attacking pairs and hence by
Claim~\ref{cl:corners} the counts for corresponding last letters.
Restore the actual vertex numbers in increasing order before using
distances in any pairing matrix. This gives at most
$(e+1)3^{(n-e)/2}$ choices for $S$ and hence the bound by the
proof of Claim~\ref{cl:cost}. Having obtained $w(P)$, apply the
arm and leg corrections in Corollary~\ref{cor:kostka}.
\end{proof}


\begin{thebibliography}{9}
\bibitem{Bla} J. Blasiak,
\href{https://doi.org/10.1007/s00209-015-1612-7}{Haglund's conjecture on
3-column Macdonald polynomials}, \emph{Math. Z.} \textbf{283} (2016), 601--628.
\bibitem{GH} I. Grojnowski and M. Haiman,
\href{https://math.berkeley.edu/~mhaiman/ftp/llt-positivity/new-version.pdf}{Affine
Hecke algebras and positivity of LLT and Macdonald polynomials}, preprint (2007).
\bibitem{GGQZ} F. Gu, P.~L. Guo, D. Qiu and M. Zhang,
A combinatorial formula for modified $(q,t)$-Kostka polynomials,
\href{https://arxiv.org/abs/2612.31157}{arXiv:2612.31157} (2026).
\bibitem{HHL} J. Haglund, M. Haiman and N. Loehr,
\href{https://doi.org/10.1090/S0894-0347-05-00485-6}{A combinatorial formula
for Macdonald polynomials}, \emph{J. Amer. Math. Soc.} \textbf{18} (2005), 735--761.
\bibitem{Hawkes} G. Hawkes,
The $q,t$-symmetry of Macdonald polynomials via a bijection on fillings,
\href{https://arxiv.org/abs/2612.15646}{arXiv:2612.15646} (2026).
\bibitem{JJL} Z. Jiang, N. Jing and N. Liu,
Positive tableau formulas for the Schur coefficients of modified Macdonald
and vertical-strip LLT polynomials,
\href{https://arxiv.org/abs/2612.32112v2}{arXiv:2612.32112v2} (2026).
\bibitem{LLT} A. Lascoux, B. Leclerc and J.-Y. Thibon,
\href{https://doi.org/10.1063/1.531807}{Ribbon tableaux, Hall--Littlewood
functions, quantum affine algebras, and unipotent varieties},
\emph{J. Math. Phys.} \textbf{38} (1997), 1041--1068.
\bibitem{EC2} R.~P. Stanley, \emph{Enumerative Combinatorics}, vol.~2,
Cambridge University Press, 1999.
\end{thebibliography}
\end{document}